\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=28mm,headheight=14pt]{geometry}
\usepackage{amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}

\newtheorem{theorem}[lemma]{Theorem}
\DeclareRobustCommand{\PaperSubtitle}{New Results on Sendov's Formula for Blumenthal's Minimax Angle}
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\begin{document}
\title[Reducing Erd\H{o}s Problem \#504 to five remaining cases]{Reducing Erd\H{o}s Problem \#504 to Five\\
Remaining Cases up to 1,024 Points\\[4pt]
{\normalfont\small\itshape \PaperSubtitle}}
\author{C. M. Hong}
\date{3 January 2027}\thanks{Orchestration AI, Inc.}
\begin{abstract}
Every set of 646 distinct planar points determines an angle of at least $162^\circ$, improving the threshold of 675 from Hamilton's combined bounds. This gives Blumenthal's minimax angle $9\pi/10$ for $646\le N\le1{,}024$. Together with prior results, it leaves only $641\le N\le645$ unresolved in Sendov's formula up to $1{,}024$ points. We reduce the geometry to cyclic word packing on nineteen positions and certify bounds of 325 and 102 for grades five and seven. On seventeen positions the exact grade-five maximum is 147.
\end{abstract}
\maketitle
\vspace{-11pt}

\section{The planar bounds}
Write $\theta(N)$ for the infimum, over sets of $N$ distinct planar points, of the largest angle determined by three of the points. We study the tenth stage of Sendov's proposed formula \cite{sendov,bloom}. The gap in its counting argument is discussed in \cite{yoo}.
\begin{theorem}\label{angles}
Every planar set with all angles strictly below $9\pi/10$ has at most $645$ points. Moreover
\[
  \theta(N)=\begin{cases}
     17\pi/19 & 513\le N\le640,\\
     9\pi/10 & 646\le N\le1{,}024.
  \end{cases}
\]
\end{theorem}

\subsection*{Contribution}
The first range follows from Hamilton's general first-band theorem \cite{ham}. Our main contribution is the lower bound $\theta(N)\ge9\pi/10$ starting at $N=646$. It matches the known upper construction. We give the geometric reduction in Proposition~\ref{sweep} and the finite packing bound in Theorem~\ref{aggregate}.

\subsection*{Cyclic rows}
Let $p=2k+1$ with $k\ge2$. A row is a cyclic word on $\Z/p\Z$ whose permitted adjacent pairs are
\[
             10,\quad 0*,\quad 1*,\quad *0,\quad *1 .
\]
A star means absence. The \emph{grade} counts the stars whose neighbors differ. A family is compatible if for every two distinct rows there is a tick $t$ with opposite present bits such that, at every tick $s$ where just one of the two rows $h$ is present,
\begin{equation}\label{rule}
             [s-t]_p\bmod 2=h(t).
\end{equation}
Here $[u]_p$ lies in $\{0,\ldots,p-1\}$. Different pairs may use different witnesses. In particular two compatible rows must disagree at some jointly present position. We call this weaker property separation.

A switch is an adjacent $10$, indexed by its zero. We impose no restriction on the number of switches in the planar application.
\subsection*{Prior work}
Metavert \cite{meta} recorded the class sizes $2\binom{k}{r}+\binom{k-1}{r-1}$ on 1 December 2026. On 4 December Ezio99 \cite{ezio} proposed them as upper bounds under a triangle condition. See also Hiseman \cite{his}. Our pair test is the ordered one in \cite{jang}.

At nineteen ticks, Hamilton's formalized stride bound \cite{ham} gives the five grade caps $(19,199,342,114,3)$ by taking the integer parts of $38\binom9r/(19-r)$ for odd $r$. Their sum is 677. The written planar grade-three estimate in \cite[\texttt{ThirdLayer}]{ham} gives $2\binom93+\binom82=196$ instead of 199. Combining these results gives an upper bound of 674 points when all angles are below $162^\circ$. Theorem~\ref{bound19} reduces the grade-five and grade-seven caps by 17 and 12, respectively. Thus the threshold for forcing $162^\circ$ falls from 675 to 646, extending that estimate to cover $646\le N\le674$. Our grade-three certificate independently gives 196 using only pairwise compatibility.

At seventeen ticks, grade five is the only gap in the table of sharp grade bounds in \cite{jang}. The other entries are $17,133,23$ for grades one, three and seven, respectively. See also Hamilton et al.\ \cite{ham}. Jangsa allowed 148 in grade five and compensated in other grades. Niu \cite{niu} obtained the same planar cutoff in another model and derived 147 under extra layer hypotheses. Theorem~\ref{main} uses only pairs and no other grades.
\section{From planar points to cyclic rows}\label{geometric}

The following proof adapts the sweep of Hamilton et al.\ \cite{ham} and jangsa's seventeen-tick exposition \cite{jang}. We give the details because the application here uses nineteen ticks. No triple test is needed.

\begin{proposition}\label{sweep}
Let $n\ge3$ and $p=2n-1$. If every angle determined by a finite planar set $Q$ is strictly less than $(1-1/n)\pi$, then either $|Q|\le 2^{n-1}$ or the sites of $Q$ give distinct pairwise compatible rows on $p$ ticks.
\end{proposition}
\begin{proof}
Assume $|Q|\ge3$. No three sites are collinear. In units of $\pi/n$ write $e(t)$ for the unit vector of bearing $t$. Order sites by increasing height $\det(e(t),X)$. When $e(t)$ points from $X$ to $Y$, the sender $X$ passes upward through the receiver $Y$. Simultaneous swaps have disjoint participants. The reverse crossing is $n$ units later.

\smallskip\noindent\emph{Integer labels.}
On the cylinder of circumference $2n$ join successive crossings along each site's height graph by directed arcs. An arc of duration $g$ has integer cost $d=\lceil g\rceil-1$. Since each site sees at least two distinct lines and the events occur in opposite pairs, $0<g<n$. If its role changes between the endpoints, the corresponding two rays make angle $n-g$ in our units, so $g>1$ and $d\ge1$.

Every simple directed circuit makes one turn. Indeed, for a circuit of $b>1$ turns take its continuous height function $h$ on a lifted interval of length $2nb$. At the first $b$ turn starts the values of $h(t+2n)-h(t)$ sum to zero. Continuity gives a repeated point on the cylinder, repeating a vertex or an open arc. Thus every simple circuit costs less than $2n$, hence at most $p$.

Take $m=p$ if a circuit attains $p$, and $m=p-1$ otherwise. Cut the cylinder away from crossings and subtract $m$ from the cost of each arc crossing the cut. No cycle has positive adjusted cost. The maximum adjusted cost of a walk ending at a vertex is finite since one may remove cycles and start anywhere. Extend this potential $a$ to lifted vertices by adding $m$ per turn. Its increase along any arc is at least $d$. With $v^*$ the crossing half a turn after $v$, put
\[
                     b(v)=a(v)+a(v^*).
\]
Then $b(v^*)=b(v)+m$ and the increment along an arc is at least $2d$. Opposite roles at a site are separated by at least two labels in either cyclic direction, since each intervening path has a role change.

When $m=2n-2$, labels $0,\ldots,m-1$ contain one crossing of each pair. Group them into consecutive pairs of labels. At each site record its unique role in each group, choosing a bit arbitrarily if absent. The meeting of any two sites distinguishes their strings of $n-1$ bits. This proves the first alternative.

\smallskip\noindent\emph{Parity alignment.}
Suppose $m=p$. An arc is tight if its increment is $2d$. The simple circuits of cost $p$ are precisely those consisting of tight arcs, by summation. Parity is constant on tight paths and well defined modulo a full turn.

Consider the strongly connected components of tight arcs that contain a circuit. Their drawings are disjoint, since intersections occur only at vertices or shared arcs. Each simple circuit is a graph over a turn. A different component is connected and must stay strictly on one side of this graph. Every internal arc and vertex of a cyclic component lies on a simple circuit there. Comparing with a fixed circuit in each component therefore orders the components vertically.

The half-turn map reverses height and changes parity. It pairs the bottom half of these components with the top half, fixing none. A tight path between halves would have to touch circuits in both middle components, whose parities differ. For a path endpoint in a middle component choose the circuit through that endpoint. An intersection with a circuit forces its parity, so no such path exists.

Mark all vertices reachable by tight paths from odd lower components or even upper components. The marked set is invariant under the half-turn and meets no other cyclic component. Add one to each marked label. Only arcs leaving the marked set lose slack, and each previously had positive integer slack. Thus all lower cost-$p$ circuits are now even and all upper ones odd. Their arcs remain tight.

Give each arc length equal to its new slack, the increment less $2d$. Let $D(v)$ be the least path length from any cost-$p$ circuit to $v$. This is finite because one may follow a site forward, change to any other site at their meeting, and continue to the desired event. It is antipodally invariant and zero on those circuits. Subtract $D$ from the labels. The triangle inequality for $D$ preserves nonnegative slack. A shortest path is now tight throughout, so each vertex has a tight incoming arc and a tight history extending backwards onto a cost-$p$ circuit.

\smallskip\noindent\emph{Order at integer time.}
Write $b$ for the adjusted labels. Move each lifted crossing at time $t$ to
\[
                  (1-\lambda)pt/n+\lambda b(v),\qquad 0\le\lambda<1.
\]
The times along every site remain strictly increasing. On each triple, every two crossings share a site, hence the event order is unchanged. Between events, comparing each pair by its latest crossing therefore gives a transitive order on every triple and hence on all sites. Every swap is adjacent since its two participants change no comparison with a third site at that instant. At any fixed nonintegral slice the order stabilizes as $\lambda$ tends to one, since there are finitely many events per period.

The lower and upper cost-$p$ circuits keep their relative order. They cannot pass one another without sharing an event or an arc, and their order varies locally constantly with $\lambda$ by observing a slice away from events. Between swaps color each site by the parity of its last label. Every even site is below every odd site. Indeed, trace tight histories backwards from the two last crossings. While both histories run, a meeting would identify a crossing or a site arc and force equal parity. Far enough back the histories lie on the ordered circuits. After the earlier last crossing that site stays at fixed rank, so the other history cannot pass it before the later last crossing. Neither site then moves before the slice.

At a swap the new color agrees with at least one old color by the tight incoming arc. If a color changes, the ascending site was even and the descending site odd. Thus an odd increment ending at an even label ends in reception, and one ending at an odd label ends in sending. This assertion concerns consecutive events along a site and remains valid if integer labels tie elsewhere.

\smallskip\noindent\emph{Rows and witnesses.}
At each site keep every event label, with sender bit one and receiver bit zero. Tied labels have the same role. In each positive gap from $t$ to $t+\Delta$ insert the terminal role at $t+2,t+4,\ldots$ strictly before the endpoint. No two absences are adjacent. Consecutive presences occur only at the end of an odd gap. Their roles agree, by role separation when $\Delta=1$ and by insertion otherwise. The color rule gives sending when the earlier label is even and reception when it is odd. Adding the parity of the label modulo two to each present bit therefore gives $10$ on adjacent presences. A half-turn reverses both role and parity, so the normalized row has period $p$.

Just after processing label $s$, precisely the sites whose last event has parity $s\bmod2$ are present. They form the bottom segment for even $s$ and the top segment for odd $s$. For a given pair let $t$ be a crossing label. Its sender is above its receiver after that crossing until their next crossing at $t+p$. At a tick $t<s<t+p$ with just one site present, the sender alone can be present only for odd $s$, and the receiver alone only for even $s$. In either case the normalized bit of the present site at $t$ is $(s-t)\bmod2$. Since the two normalized bits at $t$ differ, this proves both distinctness and \eqref{rule}.
\end{proof}

\section{Two constructions and the proof of Theorem~\ref{angles}}
\begin{proof}
Apply Proposition~\ref{sweep} with $n=10$ and then Theorem~\ref{aggregate}. This gives the first assertion and the second lower bound. For the first lower bound suppose all angles are below $17\pi/19$. Use the integer-label argument of Proposition~\ref{sweep} with unit $2\pi/19$. A full turn now has length 19, so the cost of each simple circuit is at most 18. A role change still requires a gap greater than one unit. Take $m=18$ in the potential construction. The half-turn adds 18 to the label, and the nine pairs of consecutive labels distinguish at most $512$ sites.

For the upper bounds use the constructions of \cite{sz,sendov,jang}. To specify the limiting argument, at a center $X$ with ordered directions $u_1,\ldots,u_b$ take all points
\[
             X+\sum_{j=1}^b \epsilon_j\delta^j u_j,
       \qquad \epsilon_j\in\{0,1\},
\]
where the $u_j$ are unit vectors and $\delta$ tends to zero through positive values. A ray within a cluster tends to the signed direction of the first differing bit. From any fixed vertex two rays using the same first differing bit have the same limiting sign. Distinct strings give distinct points for sufficiently small $\delta$. With ten directions equally spaced modulo $\pi$ this yields $1{,}024$ points whose largest angle has limit at most $9\pi/10$.

For $640$ points measure directions in units of $\pi/19$. Take a triangle $ABC$ whose directed sides $AB,AC,BC$ have bearings $0,1,18$, respectively. Use these lists of internal bearings:
\[
 A:\quad 3,5,\ldots,17,\qquad
 B:\quad 2,4,\ldots,16,\qquad
 C:\quad 3,5,\ldots,15 .
\]
The sizes are $256,256,128$. At each vertex, distinct internal lines and each internal line versus either incident side are separated modulo $19$ by at least two units. The triangle angles are $1,1,17$. Rays to a common external cluster coalesce in the limit. Thus every limiting angle is at most $17$ units. There are finitely many triples, so this gives the claimed infimum bound. Taking subsets gives both bands.
\end{proof}

For $641\le N\le645$ these arguments give only $17\pi/19\le\theta(N)\le9\pi/10$. The individual targets $322$ and $100$ for grades five and seven would close the gap. A joint bound of $422$ for the two grades would also suffice. 
\section{A family attaining the proposed grade counts}
The lower bound can be seen entirely in the word model. We give the three-block construction of the minimax problem \cite{his,jang} in normalized coordinates. Entries outside the indicated positions are stars. A free entry can independently be zero or one. All lists use increasing indices between $0$ and $2k$. Block $C$ has no free positions when $k=2$.
\begin{center}
\begin{tabular}{cll}
\toprule
Block & Fixed entries & Free positions\\
\midrule
$A$ & $f(0)=1,\ f(1)=0$ & $3,5,\ldots,2k-1$\\
$B$ & $f(0)=0,\ f(2k)=1$ & $2,4,\ldots,2k-2$\\
$C$ & $f(1)=f(2k-1)=1,\ f(2k)=0$ & $3,5,\ldots,2k-3$\\
\bottomrule
\end{tabular}
\end{center}
\begin{proposition}\label{lower}
The union is compatible and has, simultaneously for every odd $1\le r\le k$,
\[
                2\binom{k}{r}+\binom{k-1}{r-1}
\]
rows of grade $r$.
\end{proposition}
\begin{proof}
Every row has exactly one adjacent present pair, reading $10$. Within each block the presence set is fixed, so any differing free entry witnesses compatibility.

For $A,B$ use tick $0$. Exclusive positions of $A$ are odd and those of $B$ are even. For $A,C$ use tick $1$. The only exclusive positions are $0$ for $A$ and $2k$ for $C$, at forward distances $2k$ and $2k-1$. For $B,C$ use tick $2k$. The exclusive even positions $0,2,\ldots,2k-2$ of $B$ have odd forward distances, and the exclusive odd positions of $C$ have even forward distances. These witnesses satisfy \eqref{rule} for every choice of free bits.

In $A$ follow the positions $1,3,\ldots,2k-1,0$ and in $B$ follow $0,2,\ldots,2k$. Each list has $k$ steps across stars and starts at zero and ends at one. Exactly $r$ changes are specified by choosing $r$ of those steps. In $C$ the step from $2k$ to $1$ across position zero is a forced change. The other $k-1$ steps start and end with one, leaving $r-1$ changes to choose. This proves the count.
\end{proof}
For $k=8$ the four counts are $17,133,147,23$. In particular $2\binom85+\binom74=112+35=147$. This proves attainability without any appeal to a geometric realization.

\subsection*{Comparison with the flat-cut bound}
Hamilton's count \cite{ham} gives $(p-r)N_r\le 2p\binom{k}{r}$ for the number $N_r$ of rows of grade $r$. This follows by summing \eqref{flat} below over all ticks. At $(p,r)=(17,5)$ it gives only $N_5\le158$. Section~\ref{general} compares adjacent cuts. Section~\ref{finite} proves the sharp bound at seventeen ticks independently of that comparison.

\section{The nineteen-tick estimate}\label{other}
\begin{theorem}\label{aggregate}
A compatible family on nineteen ticks has size at most $645$. There is a compatible family of size $640$.
\end{theorem}
\begin{proof}
Fill stars by the complements of their predecessors. Only a jump star and the next bit can then be equal. The grade is odd because the number of changes around the filled binary cycle is $19-r$, an even number. There are at most nine stars. In grade one the flat count gives $18N_1\le342$. In grade nine the flat count gives $10N_9\le38$. For the other grades we obtain the following bounds. The lower column comes from one and the same family in Proposition~\ref{lower}.
\begin{center}
\begin{tabular}{rrrr}
\toprule
Grade & Legal rows & Lower & Upper\\
\midrule
1 & 171 & 19 & 19\\
3 & 3,192 & 196 & 196\\
5 & 4,883 & 322 & 325\\
7 & 1,083 & 100 & 102\\
9 & 19 & 3 & 3\\
\midrule
Total & 9,348 & 640 & 645\\
\bottomrule
\end{tabular}
\end{center}

The grade-three certificate uses flat records as described in Section~\ref{general}. At a cut with no jump a row determines one record, and separated rows have distinct records at that cut. For each of 79 successive orbits, retain one representative and all its compatible neighbors among the remaining rows. Here a cover gives the records nonnegative integer weights, and coverage is the sum over records of a row. Separation makes those records disjoint across rows. A cover of cost less than $197d$ with coverage at least $d=10^7$ on these rows precludes a family of size 197 containing the representative. By symmetry the entire orbit can then be discarded. A final cover treats the remaining rows. The 80 covers in \texttt{additional/g3.gz} have 16,794 terms and minimum slack $197d-W=10^7$.

The bounds in grades five and seven follow from the next theorem. Summation gives 645. Proposition~\ref{lower} gives the lower column simultaneously.
\end{proof}

\begin{theorem}\label{bound19}
On nineteen ticks a compatible family of grade five has size at most 325, and one of grade seven has size at most 102.
\end{theorem}
We first describe a way to test all the parity requirements on a pair at once. List its exclusive ticks in cyclic order, labeling each by its owner, zero for the first row and one for the second. Mark a gap between successive exclusive ticks if its forward length has parity different from the sum of its endpoint labels modulo two. For one exclusive tick take a gap of length $p$.

\begin{lemma}\label{gap}
With at least one exclusive tick, the number of marked gaps is odd. For a compatible pair it is one. Conversely, a common disagreement strictly inside the unique marked gap is a witness if it satisfies \eqref{rule} at the initial endpoint of that gap. Without exclusive ticks any common disagreement suffices.
\end{lemma}
\begin{proof}
The gap lengths sum to $p$, whereas each label occurs twice in the endpoint sums. Thus the number of parity mismatches is odd. At a common disagreement the owners have different bits exactly when their labels differ. The forward distances from the disagreement to consecutive exclusive ticks differ by the gap length, less $p$ precisely when the gap contains the disagreement. Since $p$ is odd, exactly that gap must be marked. Conversely the same comparison propagates the parity test from one endpoint around the list. The argument includes the single gap of length $p$.
\end{proof}

\subsection*{Binary completions and forced vacancies}
For a row $y$ form $K(y)$ by filling every star with the complement of its predecessor and toggling any subset of its jump stars. These $2^r$ binary strings all extend $y$. The sets $K(y)$ for different members of a compatible family are disjoint, since a common string would preclude any disagreement.
Let $U$ be the remaining candidates. Give these strings nonnegative integer weights $w_c$ of total $W$, with $w(K(y))\ge d>0$ for every $y\in U$, writing $w(E)=\sum_{c\in E}w_c$. For a trial row $x\in U$, let $E_x$ consist of any strings having no occupant in $U$ equal to $x$ or compatible with it. A compatible family $F\subseteq U$ containing $x$ satisfies
\[
          (|F|-1)d+w(K(x))+w(E_x)\le W .
\]

Indeed, every other member avoids both $K(x)$ and $E_x$, which are disjoint. Thus a proposed family of size $M$ cannot contain $x$ if
\[
          (M-1)d+w(K(x))+w(E_x)>W.
\]
Several such tests may use the same weights. Each assumes only its own trial row. Removing rows preserves coverage and cannot make an unavailable string available.

\begin{proof}[Proof of Theorem~\ref{bound19}]
In grade five, enumerating legal words gives $2{,}394$, $2{,}280$ and $209$ candidates with one, three and five switches. Between switches the bits go from zero to one across stars, costing at least one jump, so no higher switch count occurs.

Rotations and reflections with complementation preserve compatibility. Reflection replaces each nonzero forward distance $a$ by $19-a$, reversing its parity. The certificate for a representative $v$ may omit any previously excluded orbits. The remaining set $U$ is invariant, so any family meeting the orbit of $v$ can be moved to contain $v$. Write $N_U(v)$ for the rows of $U$ distinct from and compatible with $v$.

\smallskip\noindent\emph{Grade five.}
The certificate in \texttt{exclusion/grade5\_no326/} rules out 326 members. For an orbit test we remove the representative after selecting it and rule out 325 further members in $N_U(v)$. The residual test starts with target 326 and no selected row. Within either test let $m$ denote the remaining target and $S$ the current candidates. Each binary string covers every row it extends. This choice of $K$ includes all completions of a row. Disjointness for compatible rows still holds. The following rules suffice.

\begin{itemize}
\item Close if $|S|<m$ or a cover has total weight $W<md$ with minimum coverage $d>0$.
\item Repeat the vacancy deletion above with target $m$. Keep the original $d$ and recompute unavailable strings after simultaneous deletions.
\item Remove $x$ if a count or cover excludes $m-1$ rows in $N_S(x)$. Alternatively prove both subproblems $(N_S(x),m-1)$ and $(S\setminus\{x\},m)$.
\item At a given position branch on forbidding $10*1*$ or $*0*10$. Lemma~\ref{window} ensures that every compatible family survives in at least one child.
\end{itemize}
Each rule either proves the required exclusion or reduces it to sufficient smaller exclusions. The replay checks 10,808 instructions across 53 representative trees and one final tree. The latter omits 52 verified orbits and closes by a single cover. The remaining tested orbit stays in the final candidate set. Induction over the declared dependencies justifies each omission. The final cover therefore excludes every family of size 326.

\smallskip\noindent\emph{Grade seven.}
The stream \texttt{completion/103.gz} retains the representative as a required row and keeps the target fixed at 103. It uses the $2^7$ completions per row defined above. A branch closes if it loses the representative. For a pivot $x$, the inclusion child retains $\{x\}\cup N_S(x)$ and the other child omits $x$. A further split may omit either of two lists whose cross-pairs are all incompatible, checked directly. Degree, cover and vacancy tests then apply as before. The replay checks 28 orbits, 4,534 splits and 16,250 covers, leaving 95 candidates. Since $95<103$, this proves the second assertion.
\end{proof}

\noindent
As a separate check, the gap test and direct witness search agree on all $11{,}919{,}403$ pairs. Of these, $1{,}454{,}469$ have at least three marked gaps. Lean proves the parity comparison and the abstract loss inequality in the kernel. The finite replay is executable code.

\section{Adjacent cuts at arbitrary width}\label{general}
Fix an odd grade $1\le r\le k$ and a separated family of $N$ rows of that grade. Put
\[
 C_r=\binom{k}{r},\qquad D_r=\binom{k-1}{r-1},\qquad B_r=2C_r+D_r.
\]
Proposition~\ref{lower} attains $B_r$. We combine the chain capacities of Hamilton et al.\ \cite[\texttt{CARD-054}, Theorems B and C]{ham} with their signed count. We give a direct proof in row notation.

Index each jump by its star. Let $R_i$ and $F_i$ count the rows with $0*1$ and $1*0$, respectively, centered at $i$. Let $H_i$ and $J_i$ count the rows with $0*1*0$ and $1*0*1$, respectively, on $i-1,\ldots,i+3$. Thus $H_i$ counts rises at $i$ followed by falls at $i+2$.

\begin{theorem}\label{cuts}
At every tick $i$,
\begin{equation}\label{local}
                 N\le B_r+\min\{H_i,J_i\}.
\end{equation}
In particular, a family larger than $B_r$ must realize both five-symbol patterns at every location. More precisely, with $u_+=\max(u,0)$,
\begin{align}
 F_{i+1}+R_i-H_i&\le D_r,\qquad R_{i+1}+F_i-J_i\le D_r,\label{shared}\\
 N-B_r&\le H_i-(R_i-R_{i+1})_+-(F_{i+1}-F_i)_+,\label{refined}\\
 N-B_r&\le J_i-(F_i-F_{i+1})_+-(R_{i+1}-R_i)_+.\notag
\end{align}
\end{theorem}

\begin{proof}
Fill each star by the complement of its predecessor, obtaining $z$. Equality $z_j=z_{j+1}$ occurs precisely at a jump centered at $j$. Such equalities are isolated. A sample $z_j$ determines the bit at $j$ if present and the bit $1-z_j$ at $j-1$ if present. A step of length two changes the sample exactly when it crosses one equality.

Rotate to $i=-1$. We first give the signed count of Hamilton et al.\ \cite[\texttt{EndRise}]{ham}. If there is no jump at zero, sample $z_1,z_3,\ldots,z_{2k-1},z_0$. For no jump at $-1$, sample $z_0,z_2,\ldots,z_{2k}$. Each list covers all positions, has $r$ changes, and is determined by $z_0$ and the changing steps. Thus for fixed $z_0$ each list encodes at most $C_r$ rows by separation. In the first list $z_1=1-z_0$. In particular
\begin{equation}\label{flat}
                       N-R_0-F_0\le 2C_r .
\end{equation}
A jump at either omitted edge is a rise if $z_0=1$ and a fall if $z_0=0$. Taking the better list separately for each sign gives
\[
 N\le 2C_r+\min(R_{-1},R_0)+\min(F_{-1},F_0).
\]

Now combine falls at zero with rises at $-1$ that have no fall at $1$. These classes are disjoint. A fall at zero gives $z_0=z_1=0$ and $z_2=1$. A rise at $-1$ gives $z_{2k}=z_0=1$ and $z_1=0$. Excluding the fall at $1$ forces $z_2=1$. In both cases exactly one equality lies on the three edges from $2k$ through $0,1$ to $2$.

The samples $z_2,z_4,\ldots,z_{2k}$ start at one and change $r-1$ times. They cover ticks $1,\ldots,2k$ and any present bit at zero equals $1-z_1$. This gives the first bound in \eqref{shared}. For the other bound, a rise at zero gives $z_0=z_1=1$, with $z_2=0$ whether tick $2$ is present or absent. A fall at $-1$ gives $z_{2k}=z_0=0$, forcing a star at $1$. Excluding a rise there gives $z_1=1,z_2=0$. The same samples now start at zero and again change $r-1$ times.

Finally write $\min(a,b)=a-(a-b)_+$. Apply this to the signed count, choosing the leading terms $R_{-1},F_0$ or $F_{-1},R_0$ to match \eqref{shared}. This proves both refinements and hence \eqref{local}.
\end{proof}

\subsection*{Necessary conditions for an excess}
If $N=B_r+d$ with $d>0$, then $H_i,J_i\ge d$ at every tick. The positive parts in \eqref{refined} quantify how much more is required when the counts vary. For example, on every interval,
\[
 \sum_{j=0}^{n-1} H_{s+j}\ge nd+(R_s-R_{s+n})_++(F_{s+n}-F_s)_+ .
\]
For the full cycle there is also a direct estimate. Since every row has $r$ jumps, $\sum_i(R_i+F_i)=rN$. Using $kD_r=rC_r$ yields
\begin{equation}\label{global}
 \min\left\{\sum_i H_i,\sum_i J_i\right\}
 \ge rN-pD_r=(r-1)D_r+rd.
\end{equation}
Each occurrence is indexed by its first jump. For example, $k=9$, $r=5$ and $N=323$ require at least 285 occurrences of each pattern.
\subsection*{Every flat record can be occupied}
A flat record consists of the cut, the first sampled bit and the $r$ changing steps in the proof of \eqref{flat}. At each cut there are $2C_r$ possible records. One might hope that simultaneous occupancy at all cuts forces enough vacancies to prove $N\le B_r$. The following example rules this out under separation, even with the window exclusion of Lemma~\ref{window}.

\begin{proposition}\label{perfect}
On nineteen ticks the maximum size of a separated grade-five family is $342$. This maximum is attained by a family avoiding $*0*10$ everywhere. It occupies every flat record exactly once.
\end{proposition}
\begin{proof}
Summing \eqref{flat} gives $14N\le19\cdot252=14\cdot342$. Take the nineteen rotations of each of the following eighteen rows.
\begin{center}
\small\ttfamily
\begin{tabular}{@{}lll@{}}
*0*0*0*1*1*10*1*0*1 & *0*0*1*0*0*1*1*10*1 & *0*0*1*0*1*1*1*10*1\\
*0*0*1*10*10*1*10*1 & *0*0*1*1*0*1*1*10*1 & *0*0*1*1*10*1*0*1*1\\
*0*0*1*1*10*1*1*0*1 & *0*0*1*1*1*10*1*0*1 & *0*1*0*1*0*1*1*1*10\\
*0*1*0*1*1*10*10*10 & *0*1*0*1*1*1*10*1*1 & *0*1*10*10*10*10*10\\
*0*1*10*10*1*10*1*1 & *0*1*10*1*0*1*10*10 & *0*1*1*0*1*1*10*1*1\\
*0*1*1*0*1*1*1*10*1 & *0*1*1*10*1*10*10*1 & *0*1*1*1*0*1*1*10*1\\
\end{tabular}
\end{center}
The finite check is as follows. Represent each row by its sets $Z,O$ of zeros and ones. Check the allowed adjacencies around the cycle, count five stars with unequal neighbors and check avoidance of the stated window. For each pair of seeds $a,b$, including equal seeds, test
\[
 (Z_a\cap(O_b+t))\cup(O_a\cap(Z_b+t))\ne\varnothing
\]
for all shifts $t$, omitting $t=0$ only when $a=b$. The tests pass by the bit-mask computation in \texttt{Perfect.lean}. They prove distinctness and separation. Equality in the summed count leaves no vacant record.
\end{proof}
Hamilton et al.\ \cite[\texttt{CARD-054}, Sec.~7 and discussion of C4]{ham} already describe full packings above the proposed bound at nine and fifteen ticks. Here $H_i=J_i=20$ for all $i$ by rotation and a count on the seeds, so \eqref{local} holds with equality. This example fails ordered compatibility. For instance the fourth seed (second row, left column) and its one-tick right rotation require three distinct witnesses, as explained in Section~\ref{switches}.

\subsection*{Relation to Hamilton's chains}
For the filled row $z$ defined in Section~\ref{general}, extend $z$ periodically and set $w(t)=z_t+(t\bmod 2)\pmod 2$. Then $w(t+p)=1-w(t)$, flips are jumps, and a common disagreement gives opposite flat values. In \cite[\texttt{CARD-054}]{ham} a chain starts at $t$ if $w(t)=w(t+1)=1$ and a flip occurs at $t-2$ or $t-1$. Take $t=i+2$. Choose the even lift of $t$ modulo $p$. At this lift the alternatives are a rise at $i+1$ or a fall at $i$ without a rise at $i+2$. They give $R_{i+1}+F_i-J_i$. The antipodal slot gives $F_{i+1}+R_i-H_i$. Thus \eqref{shared} is precisely the two chain capacities. Corollary C4 counts both signs together.

\section{Switches and the order of the witness}\label{switches}
A \emph{switch} is the second tick of a $10$. Its two flanking symbols outside the pair are stars. The number of switches is odd, since the other edges each touch one star and therefore number twice the number of stars.

\begin{lemma}\label{force}
If one row switches at $s$ and another at $s+1$, the only possible witness is $s$. Thus, for any fixed nonzero displacement $a$, at most $k$ ticks $s$ can occur as the first member of a switch pair $(s,s+a)$ in some row of a compatible family.
\end{lemma}
\begin{proof}
At $s-1$ and $s+1$ the two rows are exclusively present in opposite order. Lemma~\ref{window} forces the witness into the open interval between them. If $s$ and $s+1$ both began pairs with displacement $a$, the realizing rows would be distinct, since switches in one row are at least three ticks apart. The same pair would then require witnesses $s$ and $s+a$ simultaneously. Hence the possible starts have no cyclic neighbors and number at most $\lfloor p/2\rfloor$.
\end{proof}

A row with a single switch at $s$ is present at $s+2j$, $0\le j\le k$. Its bits $x_0,\ldots,x_k$ start at zero and end at one. Its grade is the number of changes. For distinct starts the two positive forward distances sum to the odd number $p$. Exactly one is even, giving a unique ordering $s,s+2d$ with $1\le d\le k$. With $x,y$ the corresponding bit strings, compatibility is equivalent to
\begin{equation}\label{overlap}
 \exists\,0\le j\le k-d\qquad x_{d+j}=1,\quad y_j=0 .
\end{equation}
Indeed, after translation to $s=0$ the common positions are $2d,2d+2,\ldots,2k$. All exclusive positions are below $2d$, even for the first row and odd for the second. Forward distances from a common tick wrap around the odd cycle, giving precisely \eqref{overlap}.

\begin{proposition}\label{invariant}
A rotation-invariant compatible family of grade $r$ has at most
\[
             p\left\lfloor\binom{k}{r}/k\right\rfloor\le B_r
\]
members.
\end{proposition}
\begin{proof}
A row with two or more switches and its rotation by one tick contradict Lemma~\ref{force}. Thus every orbit consists of the $p$ starts of a single string $x$. Extend each string by $x_{i+k}=1-x_i$ to a sequence of period $2k$. This is consistent at $k$. Take all $2k$ translates of each extension.

These translates are distinct. Otherwise two extensions agree after a relative shift modulo $2k$. By interchanging them if necessary, a nonzero shift gives $x_{d+j}=y_j$ throughout $0\le j\le k-d$ for some $1\le d\le k$. For $d=k$ this already contradicts $x_k=1\ne 0=y_0$. For $d<k$ both starts occur, contradicting \eqref{overlap} even for translates of the same extension. A zero shift identifies the original strings. Each translate is specified by its first bit and the $r$ changes among the next $k$ steps, giving at most $2\binom{k}{r}$ possibilities. Thus there are at most $\lfloor C_r/k\rfloor$ orbits. Since $kD_r=rC_r$,
\[
 p\lfloor C_r/k\rfloor\le 2C_r+D_r/r\le B_r .
\]
The last inequality is strict for $r\ge3$. At $k=9,r=5$ the rotation-invariant bound is $266$, compared with $B_5=322$.
\end{proof}

\section{The single-switch maximum on nineteen ticks}\label{single}
\begin{theorem}\label{singlemax}
Among compatible grade-five rows on nineteen ticks with exactly one switch per row, the maximum family size is $322$. No invariance assumption is needed.
\end{theorem}
\begin{proof}

Proposition~\ref{lower} gives $322$ rows with one switch. There are $19\binom95=2{,}394$ candidates, since the switch and the five changing steps determine the row. Apply the proof of Theorem~\ref{bound19} to these candidates alone, with $M=323$. The stream \texttt{completion/323.gz} tests 57 orbits and uses seven binary splits. Its 129 covers include 64 terminal covers. The other covers justify 1,376 deletions. The remaining 304 rows cannot contain a family of size 323.
\end{proof}

\subsection*{An independent verification}
Alternatively, branch on the two windows of Lemma~\ref{window}. The symmetry calculation in Section~\ref{finite} gives $(2^{19}+18\cdot2)/38=13{,}798$ cases for the single-switch search. The second certificate, \texttt{nineteen/single19.gz}, splits further on mutually incompatible lists as specified in the supplement. Each leaf gives flat records nonnegative integer weights with minimum coverage at least $b>0$ and total weight below $323b$. Separation implies the bound by summation.
There are $19\cdot252=4{,}788$ records. Each candidate occupies fourteen and each record has seven candidates. To see the latter count at any odd width, fix the flat cut at zero and denote the sampled bits by $a_0,\ldots,a_k$, where $a_k=1-a_0$. Write the binary completion
\[
 (1-a_0,a_0),\ (1-a_1,a_1),\ \ldots,\ (1-a_{k-1},a_{k-1}),\ a_0
\]
on ticks $0,\ldots,2k$. Every present bit is prescribed by these samples. The completion has $r$ equal edges, all between successive displayed groups. The wrap edge is unequal. Any $10$ edge can be the unique switch. Retain its two endpoints and alternate absence and presence along the remaining arc. The unequal switch edge leaves the other edges partitioned into steps across stars. The equal edges are isolated, so each step contains at most one and exactly $r$ steps contain one. Thus the grade is $r$. The displayed pairs recover the prescribed samples, and tick zero is flat since its two neighbors agree. Conversely the switch determines the row. The unequal edges divide equally into $10$ and $01$, giving $(p-r)/2$ choices.

The certificate contains $15{,}214$ leaf covers with $5{,}321{,}348$ weighted terms. At most thirteen additional splits occur along any path. The Python checker independently tests the parity rule for every pair excluded by each split used. The Lean executable generates the records from the five changes and the start, then checks the masks, branches and integer inequalities. Both read \texttt{single19.gz} after decompression.

\section{The seventeen-tick comparison}\label{finite}
\begin{theorem}\label{main}
Among the $1,598$ legal grade-five rows on seventeen ticks, the largest pairwise compatible family has exactly $147$ members.
\end{theorem}

\begin{lemma}\label{window}
Suppose the two ends of a forward interval of positive even length less than $p$ are exclusively present in opposite rows. Every compatibility witness must lie strictly inside the interval. In particular the following windows cannot coexist at the same location:
\[
                  L=10*1*,\qquad R=*0*10 .
\]
\end{lemma}
\begin{proof}
A witness cannot be an endpoint. If a witness lies outside the interval, its forward path to the second endpoint passes the first without completing another turn. The distances thus differ by the even interval length. When the length is $p-1$ there is no outside tick. Equation \eqref{rule} would require equal witness bits. Inside the displayed windows the three middle symbols agree. 
\end{proof}

At each tick $s$ ban either $L$ or $R$ on $s-1,\ldots,s+3$, using mask bit one for $L$. If both are absent either choice works. Every compatible family lies in a branch. Rotations preserve the test. Under $i\mapsto-i$ with complementation of present bits the grade is unchanged and every nonzero distance $d$ becomes $p-d$. This preserves \eqref{rule} and exchanges $L$ and $R$ at indices $s$ and $-s-2$. A complemented reflection fixes no mask because it complements its fixed coordinate. Each nonidentity rotation at prime length 17 fixes just the constant masks. Burnside's lemma gives
\[
          \frac{2^{17}+16\cdot2}{34}=3856
\]
classes. One orbit has size two and the others have size 34.

\begin{lemma}\label{weight}
For a list $G$ of rows let $a_c$ be nonnegative integer weights on binary strings. Write $c\succeq f$ when $c$ agrees with every present bit of $f$. If
\[
 \sum_{c\succeq f}a_c\ge d\quad(f\in G),\qquad
 \sum_c a_c<148d,\qquad d>0,
\]
then no separated subfamily of $G$ has size 148.
\end{lemma}
\begin{proof}
A binary string cannot extend two separated rows. Summing the coverage inequalities over 148 selected rows therefore contradicts the strict cost inequality.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main}]
Proposition \ref{lower} gives the lower bound. For each mask representative initialize $S$ to the legal grade-five rows satisfying its bans. At a step cover either all of $S$ or
\[
 G_v=\{v\}\cup\{u\in S\setminus\{v\}:u\text{ is compatible with }v\},
 \qquad v\in S.
\]
A cover of $S$ closes the branch. A cover of $G_v$ removes only $v$, since any compatible 148-set still in $S$ containing $v$ lies in $G_v$. Inductively any such set survives every deletion. The integer verification below exhausts every branch, a contradiction. A larger family would contain a 148-set.
\end{proof}

The two programs \texttt{replay.cpp} and \texttt{independent.py} check \texttt{covers.gz}. The first verifier enumerates rows in order $*,0,1$ with cyclic adjacency and exactly five counted stars. The second enumerates presence masks, forces $10$ at every present adjacency and tries all free bits. Both produce 1,598 rows. The second checks the parity rule both by bit masks and by alternating the order starting at each possible witness. The 251,515 incompatible unordered pairs agree with the count in \cite{jang}.

For each row fill every star by the complement of its left neighbor. Toggle any subset of the five counted stars, taking the first in increasing index order as most significant. Number distinct strings from zero on first encounter. This gives 8,704 strings. Direct matching verifies 51,136 incidences. 

Each case header gives the least mask in the orbit and the number of steps. A step lists the live row index ($-1$ for the entire list), $d$, the term count and terms $10^7 c+a_c$ with $0\le a_c<10^7$. The checkers recompute the required live set, verify Lemma \ref{weight} and require exact exhaustion. All 213,536 covers pass, with at most 271 per branch and minimum slack $148d-\sum_c a_c=1$. The checkers use signed 64-bit and arbitrary-precision integers, respectively.

\subsection*{The seventeen-tick application}
Proposition~\ref{sweep} gives the reduction to rows for $n=9$. The other grade bounds $17,133,23$ needed for the $320$ cutoff here are taken from jangsa's unrefereed note \cite{jang}. The nineteen-tick results do not use these bounds.

\section{Reproducibility}
The accompanying \texttt{Erdos\_504\_Five\_Remaining\_Cases.zip} contains the proof data, source and replay instructions. Extract it and run \texttt{sh verify.sh} with Python 3.10 or later, C++17, gzip and Lean 4.19.0. The main replay needs no optimization solver.

For grade five, \texttt{exclusion/exact.py} recursively builds legal words and checks coverage and deletions with arbitrary-precision integers. A second implementation, \texttt{exclusion/check.py}, enumerates presence masks and uses NumPy. For grade seven, Python expands the proof stream into a trace whose individual steps are checked by a Lean executable. The older grade-five executable replay proves only the weaker bound of 326.

The Lean kernel verifies abstract counting, splitting and pruning results and the final arithmetic conditional on the grade bounds. The numerical exclusion of 326 rows in grade five, the correspondence of the certificate readers to the mathematical model and the geometric transfer have no end-to-end kernel proof.

{\linespread{1.075}\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}}

\end{document}